\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Continuity at the threshold for one-dimensional percolation heavier than the inverse square},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, continuous phase transition, inverse-square interaction, slowly varying function, renormalization}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\cl}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Continuity at the threshold for one-dimensional\\percolation heavier than the inverse square}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25537922}}
\begin{document}
\maketitle

\begin{abstract}
In independent percolation on \(\Z\), join \(x\) and \(y\) with probability \(1-e^{-\lambda J_{|x-y|}}\), where \(\sum_nJ_n<\infty\). When \(J_n\) is of order \(n^{-2}\) the density of the infinite cluster jumps at the critical value \(\lambda_c\). Bäumler and Hutchcroft conjectured that it vanishes at \(\lambda_c\) as soon as \(n^2J_n\to\infty\). We prove this for kernels with regular decay, namely when \(J_v\le C(u/v)^sJ_u\) for all large \(u\le v\) and some \(s>1\). This includes \(J_n=n^{-2}g(n)\) for every slowly varying \(g\to\infty\), however slowly \(g\) grows. For irregular kernels we give a sufficient condition that compares the total coupling across the boundary of a block with the smallest couplings inside it.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(J_1,J_2,\dots\ge0\) with \(\sum_nJ_n<\infty\). For \(\lambda\ge0\) open each pair \(\{x,y\}\subset\Z\) independently with probability \(1-\exp(-\lambda J_{|x-y|})\), and let
\[
 \theta(\lambda)=\Pp_\lambda(0\leftrightarrow\infty),\qquad \lambda_c=\inf\{\lambda:\theta(\lambda)>0\}.
\]
If \(n^2J_n\) has a limit in \((0,\infty)\) then \(\theta(\lambda_c)>0\), by Aizenman and Newman \cite{AN}. If \(J_n\ge cn^{-s}\) for some \(s<2\) then \(\theta(\lambda_c)=0\), by Berger \cite[Theorem~2.6 and Corollary~2.7]{Be}. Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjecture that \(\theta(\lambda_c)=0\) under the minimal assumption
\begin{equation}\label{eq:heavy}
 n^2J_n\longrightarrow\infty,
\end{equation}
and note that existing methods appear to need an additional logarithmic factor. If \(J_n\ge cn^{-2}(\log(e+n))^\kappa\) for all \(n\ge1\), with \(\kappa>2\), this was proved in \cite{P1}. Under \eqref{eq:heavy} one has \(0<\lambda_c<\infty\) \cite{NS}.

\begin{theorem}\label{thm:regular}
Assume \eqref{eq:heavy}, and suppose that there are \(s>1\), \(C<\infty\) and \(u_0\) with
\begin{equation}\label{eq:regular}
 J_v\le C\Bigl(\frac uv\Bigr)^sJ_u\qquad\text{for all }v\ge u\ge u_0.
\end{equation}
Then \(\theta(\lambda_c)=0\).
\end{theorem}

If \(c_1g(n)/n^2\le J_n\le c_2g(n)/n^2\) for large \(n\), with \(0<c_1\le c_2\) and \(g\) slowly varying, then \eqref{eq:regular} holds for every \(s<2\) by Potter's bounds \cite[Theorem~1.5.6]{BGT}. So the transition is continuous if, for large \(n\), \(J_n=n^{-2}\log\log n\) or \(J_n=n^{-2}(\log n)^\kappa\) with any \(\kappa>0\). Since \(\theta\) is right-continuous \cite[proof of Theorem~1.1]{P2}, \(\theta(\lambda_c)=0\) is the same as continuity at \(\lambda_c\).

We obtain Theorem~\ref{thm:regular} from a condition without regularity. Under \eqref{eq:heavy} we can fix \(n_0\) with \(J_d>0\) for \(d\ge n_0\). For \(M\ge n_0\) let
\[
 a_M=\min_{n_0\le d\le M}J_d,\qquad h(M)=M^2a_M,
\]
let \(h(M)=0\) for \(M<n_0\), and for \(N\ge1\) let
\[
 \Phi(N)=\sum_{d\ge1}\min(d,N)J_d.
\]
The mean number of open pairs that join a block of length \(N\) to the points on its right is at most \(\lambda\Phi(N)\).

\begin{theorem}\label{thm:general}
Assume \eqref{eq:heavy} and
\begin{equation}\label{eq:C}
 \inf_{m\ge1}\ \liminf_{k\to\infty}\ \frac{2^{-m}\,\Phi(2^k)}{\sum_{0\le j\le k-m}h(2^j)}=0.
\end{equation}
Then \(\theta(\lambda_c)=0\).
\end{theorem}

Under \eqref{eq:heavy}, condition \eqref{eq:C} does not depend on the choice of \(n_0\). Since \(J_M\to0\), two choices give the same \(a_M\) for large \(M\), and \(h(M)\to\infty\) by \eqref{eq:hinf} below.

\paragraph{The idea.} We use the method of \cite{P2}, which treats \(n^2J_n\to B\in(0,\infty)\) and determines the density \(\theta(\lambda_c)\) there. It rests on the mean excess per vertex, that is edges minus vertices plus components. Removing couplings of small total mass \(\ell\) lowers it by at least \(\theta^2\ell\) to first order, where \(\theta\) is the density before the removal. The excess of a block falls short of its share by at most \(\lambda\Phi\). Comparing the two at a suitable scale shows that a block contains an internal cluster of density \(\eta\) with probability at least \(\eta\), for a fixed \(\eta>0\). In \cite{P2} this comparison is refined until the density of the cluster is exactly \(\theta\). Here a fixed positive density is enough. Finitely many blocks together contain such a cluster with probability close to \(1\), and by \eqref{eq:heavy} two such clusters at distance comparable to their size are joined by many edges, however small \(\eta\) is. A renormalization criterion then gives percolation at some \(\lambda<\lambda_c\). When \(n^2J_n\) has a limit in \((0,\infty)\), what fails is this joining by many edges.

The strategy of excluding a positive density at \(\lambda_c\) by a finite-block criterion goes back to \cite{Be}; see also \cite{BH}. The deficit \(c_K\) and its monotonicity, the comparison of two scales in Section~\ref{sec:block} and the first-order response with a field of strength \(2\ell\) are due to Bhattacharya \cite{Bh} for Ising chains. They were adapted to percolation in \cite{P2}. Here the comparison is made for growing \(n^2J_n\), where a fixed positive density suffices.

\section{Inputs}\label{sec:inputs}

A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\). Let \(G_K\) be the random multigraph on \(\Z\) in which the pairs \(\{x,y\}\) carry independent Poisson numbers of edges with means \(K_{|x-y|}\). Its clusters are those of percolation with probabilities \(1-\exp(-K_{|x-y|})\). Write \(\Pp_K\) for its law, \(\theta_K\) for the density of its infinite cluster, and \(\Pp^N_K\) for the law of the graph induced on \([1,N]\). An \emph{internal cluster} of an interval is a cluster of the graph induced on it. Let \(q_K(N)\) be the expectation of
\[
 \#\text{edges}-\#\text{vertices}+\#\text{components}
\]
for the graph induced on \([1,N]\), with \(q_K(0)=0\).

\begin{lemma}[{\cite[Lemma~2.1]{P2}}]\label{lem:excess}
Let \(K\) be a kernel. The limit \(p_K=\lim_Nq_K(N)/N\) exists, and \(c_K(N)=Np_K-q_K(N)\) is nonnegative, nondecreasing in \(N\) and at most \(\sum_d\min(d,N)K_d\). If \(H\le K\), \(D=K-H\) and \(K^u=H+uD\), then
\[
 q_K(N)-q_H(N)=\int_0^1\sum_{1\le i<l\le N}D_{l-i}\,\Pp^N_{K^u}(i\leftrightarrow l)\,\dd u.
\]
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.1]{P2}}]\label{lem:response}
Let \(K\) be a kernel and \(\theta=\theta_K\). Let \(0\le D_k\le K\) be kernels with \(\ell_k=\sum_dD_k(d)>0\) and \(\ell_k\to0\) as \(k\to\infty\). Then \(p_K-p_{K-D_k}\ge\theta^2\ell_k-o(\ell_k)\).
\end{lemma}

\begin{proposition}[{\cite[Proposition~6.1]{P2}}]\label{prop:site}
For every \(a>1\) there are \(p_*<1\) and \(D_*<\infty\) with the following property. Let the sites of \(\Z\) be present independently with probability at least \(p_*\). Given the present sites, let the pairs \(\{i,j\}\) of present sites be open independently, with probability at least \(1-\exp(-a/(|i-j|+1)^2)\) if \(|i-j|\ge2\) and at least \(1-e^{-D_*}\) if \(|i-j|=1\). Then there is an infinite cluster with positive probability.
\end{proposition}

Proposition~\ref{prop:site} is a form of results of Newman and Schulman \cite{NS} and of Imbrie and Newman \cite{IN}, and its proof in \cite{P2} follows Duminil-Copin, Garban and Tassion \cite{DGT}.

\section{A block with a cluster of positive density}\label{sec:block}

We first note that \eqref{eq:heavy} implies
\begin{equation}\label{eq:hinf}
 h(M)\longrightarrow\infty\qquad(M\to\infty).
\end{equation}
Given \(A\), let \(d_A\ge n_0\) be such that \(d^2J_d\ge A\) for \(d\ge d_A\). If \(d_A\le d\le M\) then \(M^2J_d\ge(M/d)^2A\ge A\). If \(n_0\le d<d_A\) then \(M^2J_d\ge M^2\min_{n_0\le i<d_A}J_i\to\infty\).

\begin{proposition}\label{prop:block}
Assume \eqref{eq:heavy}, \eqref{eq:C} and \(\theta(\lambda)>0\). There are \(\eta>0\) and infinitely many \(N\) such that, with \(\Pp_\lambda\)-probability at least \(\eta\), some internal cluster of \([1,N]\) has at least \(\eta N\) points.
\end{proposition}

\begin{proof}
Write \(K=\lambda J\) and \(\theta=\theta(\lambda)\). By \eqref{eq:C} we can fix \(m\ge1\) with
\begin{equation}\label{eq:mchoice}
 \liminf_{k\to\infty}\frac{\Phi(2^k)}{2^m\sum_{0\le j\le k-m}h(2^j)}<\frac{\theta^2}{16}.
\end{equation}

\emph{Choice of scale.} We claim that for infinitely many \(k\), with \(N=2^k\) and \(M=2^{k-m}\),
\begin{equation}\label{eq:scale}
 c_K(N)-c_K(N/2)\le\frac{\theta^2}8\,\lambda NMa_M.
\end{equation}
Suppose that \eqref{eq:scale} fails for all \(k\ge k_1\), where \(2^{k_1-m}\ge n_0\). Since \(NMa_M=2^mh(2^{k-m})\) and \(c_K\ge0\), summation gives for \(k\ge k_1\)
\[
 c_K(2^k)\ge\frac{\theta^2\lambda}8\,2^m\sum_{j=k_1-m}^{k-m}h(2^j).
\]
By Lemma~\ref{lem:excess}, \(c_K(2^k)\le\lambda\Phi(2^k)\). By \eqref{eq:hinf} the omitted terms with \(j<k_1-m\) do not matter as \(k\to\infty\). So the lower limit in \eqref{eq:mchoice} is at least \(\theta^2/8\), a contradiction.

\emph{Removing a flat layer.} Take \(k\) as in the claim and let \(D_d=\lambda a_M\1\{n_0\le d\le M\}\). Then \(D\le K\), and \(\ell=\sum_dD_d=\lambda a_M(M-n_0+1)\). As \(k\to\infty\) along the claim, \(\ell\sim\lambda a_MM\), and \(\ell\to0\) because \(Ma_M/2\le\sum_{M/2\le d\le M}J_d\). Let \(H=K-D\), \(\Delta=p_K-p_H\) and
\[
 F(n)=q_K(n)-q_H(n)=n\Delta-c_K(n)+c_H(n).
\]
By Lemma~\ref{lem:excess}, \(F(N/2)\ge0\) and \(c_H\) is nondecreasing. With Lemma~\ref{lem:response} and \eqref{eq:scale} we get, for large \(k\),
\begin{align*}
 F(N)&\ge F(N)-F(N/2)\ge\frac N2\Delta-\bigl[c_K(N)-c_K(N/2)\bigr]\\
 &\ge\frac N2\,(1-o(1))\,\theta^2\lambda a_MM-\frac{\theta^2}8\,\lambda NMa_M\ \ge\ \frac{\theta^2}4\,\lambda NMa_M.
\end{align*}
On the other hand \(K^u\le K\) in Lemma~\ref{lem:excess} gives
\[
 F(N)\le\lambda a_M\sum_{1\le i<l\le N}\Pp^N_K(i\leftrightarrow l)\le\frac{\lambda a_M}2\,\E\sum_\cl|\cl|^2,
\]
where \(\cl\) runs over the internal clusters of \([1,N]\). Let \(Z\) be the largest value of \(|\cl|/N\). Then \(\sum_\cl|\cl|^2\le ZN^2\), and so \(\E Z\ge\theta^2M/(2N)=\theta^22^{-m}/2\). Put \(\eta=\theta^22^{-m}/4\). Since \(Z\le1\), \(\Pp(Z\ge\eta)\ge\E Z-\eta\ge\eta\).
\end{proof}

\section{Percolation below the threshold}\label{sec:below}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Suppose that \(\theta(\lambda_c)>0\). Let \(\eta\) be as in Proposition~\ref{prop:block} for \(\lambda=\lambda_c\), and let \(p_*,D_*\) be as in Proposition~\ref{prop:site} for \(a=2\). Choose an integer \(q\) with \((1-\eta)^q<1-p_*\) and put \(\theta'=\eta/q\). Only now choose \(B'\) with
\[
 \frac{\lambda_c}2\,B'\theta'^2\ge\max(2,16D_*),
\]
then \(n_1\) with \(J_d\ge B'/d^2\) for \(d\ge n_1\), which exists by \eqref{eq:heavy}, and then \(N\) as in Proposition~\ref{prop:block} so large that \(L=qN\) satisfies \(L\ge2n_1/\theta'\).

\emph{Good blocks.} Call a block of length \(L\) good if it has an internal cluster with at least \(\theta'L=\eta N\) points. The block consists of \(q\) disjoint blocks of length \(N\). The graphs induced on them are independent, and an internal cluster of one of them lies in an internal cluster of the block. So the block is good with \(\Pp_{\lambda_c}\)-probability at least \(1-(1-\eta)^q>p_*\). This probability depends on finitely many pairs and is continuous in \(\lambda\). Hence there is \(\lambda\in(\lambda_c/2,\lambda_c)\) with \(\Pp_\lambda([1,L]\text{ is good})>p_*\).

\emph{Edges between good blocks.} Fix this \(\lambda\). Partition \(\Z\) into translates \((I_i)_{i\in\Z}\) of \([1,L]\) in their natural order, and in each good block choose an internal cluster \(C_i\) with \(|C_i|\ge\theta'L\) by a fixed rule. Blocks are good independently. Given the configurations inside the blocks, \(C_i\) and \(C_j\) are joined by an open edge independently for different pairs of good blocks, with probability \(1-\exp(-\lambda\sum_{x\in C_i,\,y\in C_j}J_{|x-y|})\).

If \(|i-j|=d\ge2\), all distances \(|x-y|\) lie in \([L,(d+1)L]\) and are at least \(n_1\). The exponent is at least
\[
 \frac{\lambda B'(\theta'L)^2}{((d+1)L)^2}\ge\frac2{(d+1)^2}.
\]
If \(j=i+1\), remove from \(C_i\) the points among the last \(n_1\) points of \(I_i\). At least \(\theta'L-n_1\ge\theta'L/2\) points remain, and their distances to \(C_j\) lie in \([n_1,2L]\). The exponent is at least
\[
 \lambda B'\,\frac{(\theta'L/2)(\theta'L)}{(2L)^2}=\frac{\lambda B'\theta'^2}8\ge D_*.
\]
These lower bounds do not depend on the configurations inside the blocks. So the block process dominates the process of Proposition~\ref{prop:site} with \(a=2\) in which the present sites are the good blocks, and there is an infinite cluster with positive probability at \(\lambda<\lambda_c\). This contradicts the definition of \(\lambda_c\).
\end{proof}

\section{Regular kernels}\label{sec:regular}

\begin{proof}[Proof of Theorem~\ref{thm:regular}]
We verify \eqref{eq:C}. Lowering \(s\) we may assume \(1<s<2\). Put \(\rho=2^{2-s}\in(1,2)\) and take \(n_0\ge u_0\). Let \(G_j=4^jJ_{2^j}\). The constants \(C_1,C_2,\dots\) do not depend on \(k\) or \(m\), and all indices \(j\) below satisfy \(2^j\ge n_0\).

By \eqref{eq:regular}, \(J_d\ge J_M/C\) for \(n_0\le d\le M\), so \(h(2^j)\ge G_j/C\). Also \(G_{j+i}\le C\rho^iG_j\) for \(i\ge0\), and \(J_d\le CJ_{2^j}\) for \(2^j<d\le2^{j+1}\). Therefore
\[
 \sum_{d\le2^k}dJ_d\le C_1+\sum_{j<k}2^{j+1}\,2^j\,CJ_{2^j}=C_1+2C\sum_{j<k}G_j
\]
and
\[
 2^k\sum_{d>2^k}J_d\le2^k\sum_{i\ge0}2^{k+i}CJ_{2^{k+i}}=C\sum_{i\ge0}2^{-i}G_{k+i}\le C^2G_k\sum_{i\ge0}\Bigl(\frac\rho2\Bigr)^i.
\]
So \(\Phi(2^k)\le C_1+C_2\sum_{j\le k}G_j\). For fixed \(m\ge1\) and large \(k\),
\[
 \sum_{j\le k}G_j\le\sum_{j\le k-m}G_j+\sum_{i=1}^mC\rho^iG_{k-m}\le C_3\,\rho^m\sum_{j\le k-m}G_j.
\]
Since \(G_j\to\infty\), it follows that
\[
 \limsup_{k\to\infty}\frac{2^{-m}\Phi(2^k)}{\sum_{0\le j\le k-m}h(2^j)}\le C_4\Bigl(\frac\rho2\Bigr)^m,
\]
which tends to \(0\) as \(m\to\infty\). So \eqref{eq:C} holds, and Theorem~\ref{thm:general} applies.
\end{proof}

\section{What is left}\label{sec:left}

\begin{remark}[Irregular kernels]
Condition \eqref{eq:C} can fail under \eqref{eq:heavy} in two ways. The kernel can have spikes, that is couplings far above the running minimum \(a_M\) at distances up to \(M\). Or its tail can be so heavy at all large scales that \(N\sum_{d>N}J_d\) dominates, for instance when stretches of suitable lengths with \(J_n\) close to \(n^{-2}\) alternate with stretches of much slower decay. In both cases many edges leave a block, and the bound \(c_K\le\lambda\Phi\) is too weak to be compared with the effect of the removed layer. Some of these kernels are covered by \cite{Be} or \cite{P1}, which need only a lower bound on \(J\). In general the conjecture of \cite{BH} remains open for them.
\end{remark}

\begin{remark}[Higher dimensions]
For kernels on \(\Z^d\) with \(d\ge2\) that are close to \(|x|^{-2d}\), the short edges alone make the deficit of a box of side \(N\) of order \(N^{d-1}\). This exceeds the gain from the removed layer as long as \(|x|^{2d}J_x\) grows more slowly than \(|x|^{d-1}\), so the argument does not extend to them in this form.
\end{remark}

\end{document}